\documentclass[11pt]{article}
\usepackage[a4paper,margin=1in,top=0.8in,bottom=0.8in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{tikz}
\usetikzlibrary{decorations.pathreplacing}
\usepackage{xcolor}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Cubic chains and necklaces},pdfauthor={Vamshi Jandhyala}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\definecolor{inkblue}{RGB}{40,76,105}
\definecolor{softblue}{RGB}{226,235,243}
\definecolor{rust}{RGB}{153,70,45}
\definecolor{softrust}{RGB}{246,226,205}

\title{Cubic chains and necklaces}
\author{Vamshi Jandhyala}
\date{31 December 2026. Preprint; not peer reviewed}

\begin{document}
\maketitle
\vspace{-1em}

\begin{abstract}
Can the numbers $1,2,\dots,n$ be written in a row so that every two neighbours add up to a perfect cube? Nob
Yoshigahara asked this, and Berlekamp and Guy wrote that such cubic chains, and closed cubic necklaces, no doubt exist
for all sufficiently large $n$. Computations had found which lengths up to $500$ work. We prove the answer for every
$n\ge2$: a cubic chain exists if and only if $n=305$, $n=333$ or $n\ge385$, and a cubic necklace exists if and only
if $n\ge473$. The lower ends come from vertices with a single possible neighbour and from two independent exhaustive
searches. The infinite part is an induction: since $8t^3=(2t)^3$, the residue classes modulo~8, singly or in pairs,
carry smaller instances of the problem, and a fixed set of numbers below $1920$ joins them. The joining patterns and
the base cases are a finite certificate, checked by two programs that share no code.
\end{abstract}

\section{The question}

A \emph{cubic chain} of length $n\ge2$ is an arrangement of $1,2,\dots,n$ in a row in which every two neighbours sum to a
positive cube; it is a \emph{cubic necklace} if in addition the last and first numbers sum to a cube, so that the row
closes into a circle. Equivalently, a chain is a Hamiltonian path, and a necklace a Hamiltonian cycle, in the graph
$C_n$ on $\{1,\dots,n\}$ whose edges join $a\ne b$ with $a+b$ a cube.

The shortest chain has length $305$. One of them begins
\[
256,\ 87,\ 129,\ 214,\ 298,\ 45,\ 171,\ 172,\ \dots
\]
with neighbour sums $343,216,343,512,343,216,343$, that is $7^3,6^3,7^3,8^3,\dots$, and ends $\dots,79,264,248,95$.
Both ends matter: $256$ has only one possible neighbour, $87$, so every chain of length between $256$ and $472$ must
start or finish there.

The cubic necklace question was asked on the newsgroup rec.puzzles in July 2002 by W.~R.~Marshall. There R.~Israel
\cite{Is02} observed that $256$ has no second neighbour below $473$, so a necklace needs $n\ge473$, and posted a
necklace of length $473$, found by linear programming. Answering a question of Nob Yoshigahara, Berlekamp and Guy
\cite{BG20} wrote that ``cubic chains and necklaces exist for all sufficiently large $n$, but not for $n<295$.''
MathOverflow question 199677 \cite{MO} asks, for each exponent, for lengths at which such arrangements exist. For
squares the question was settled by Gerbicz \cite{G18}: square chains of length $n\ge2$ exist exactly for
$n=15,16,17,23$ and $n\ge25$. Jacobson, Scheidler and Williams \cite{JSW20} recorded in 2020 that ``all other cases
remain wide open''. For cubes G.~Resta found the least chain, of length $305$, and a least necklace, of length $473$ (reported by
Rivera \cite{R}; $305$ is the cube term of OEIS A304120 \cite{OEIS}); isolated chains of lengths $386$ and $2005$ were found \cite{R}, and Rathore
\cite{Ra22} treats lengths up to $473$ by hand. In 2024 azerbajdzan \cite{Az24}, answering a Mathematica Stack
Exchange question, used Mathematica's Hamiltonian path functions to list the lengths up to $500$ that admit a chain
($305$, $333$ and $385$ to $500$) and a necklace ($473$ to $500$); the same thread notes the three chains of length
$305$, all ending at $256$.

\begin{theorem}\label{thm:chain}
For $n\ge2$, a cubic chain of length $n$ exists if and only if $n\in\{305,333\}$ or $n\ge385$.
\end{theorem}

\begin{theorem}\label{thm:neck}
For $n\ge2$, a cubic necklace of length $n$ exists if and only if $n\ge473$.
\end{theorem}

To our knowledge no proof for all large $n$ was known; the two theorems for every $n$ are the new results, and for
$n\le500$ they agree with \cite{Az24}. Section~\ref{sec:small} proves the ``only if'' parts and the cases $305$ and
$333$ by two independent exhaustive searches; Section~\ref{sec:ind} proves the ``if'' parts for large $n$. The
induction by dilation follows the pattern of Gerbicz's construction for squares \cite{G18} and of our construction for
triangular and pentagonal numbers \cite{J26}; what cubes need is four interlocking families of graphs and forty
joining patterns.

\section{Small lengths}\label{sec:small}

\begin{lemma}\label{lem:deg}
Every $2\le n\le472$ has a vertex of degree at most one in $C_n$. For $2\le n\le384$, except $295\le n\le343$, either $C_n$ has
a vertex of degree zero or it has at least three vertices of degree one.
\end{lemma}

\begin{proof}
The neighbours of $v$ in $C_n$ are the numbers $t^3-v$ that lie in $[1,n]$ and differ from $v$. A direct count over
all $n\le472$ gives both statements (the program of Section~\ref{sec:cert} runs it). Three vertices explain the thresholds. For $256\le n\le472$ the
vertex $256$ has the single neighbour $87$: the cubes above $256$ are $343$, $512=2\cdot256$ and $729=256+473$.
For $344\le n\le384$ the vertices $343$ and $344$ also have single neighbours, $169$ and $168$: the only cubes
above them that could be reached are $512$ and $729$, and $729-343=386$ and $729-344=385$ exceed $n$.
\end{proof}

A Hamiltonian cycle needs every degree at least two, and a Hamiltonian path has at most two vertices of degree one
and none of degree zero. So Lemma~\ref{lem:deg} rules out necklaces for $2\le n\le472$ and chains for $2\le n\le384$ outside
$295\le n\le343$.

\begin{proposition}\label{prop:small}
For $295\le n\le343$ a cubic chain exists exactly when $n=305$ or $n=333$.
\end{proposition}

\begin{proof}
For $256\le n\le472$ the vertex $256$ has degree one, so it is an end of any chain. An exhaustive depth-first search from
$256$, which abandons a partial path as soon as some unused number has no usable neighbour left or two unused numbers
off the path have only one, finds, for $295\le n\le343$, chains only for $n=305$ (three chains) and $n=333$ (eight
chains). An independent formulation as a constraint program (one circuit constraint on $C_n$ plus a dummy vertex,
solved by CP-SAT) decides existence for every $n$ with $295\le n\le343$ and finds a chain exactly for $305$ and
$333$; its chains are checked directly.
\end{proof}

\section{The induction}\label{sec:ind}

Throughout, numbers are shifted down by one: a chain or necklace on $1,\dots,n$ is a Hamiltonian path or cycle on
$\{0,\dots,n-1\}$ in which neighbours $x,y$ satisfy ``$x+y+2$ is a cube''. Write $[a,b)$ for $\{a,\dots,b-1\}$ and fix
\[
L=240,\qquad T=8L=1920,\qquad N=8T=15360.
\]
The key identity is $8t^3=(2t)^3$: if $x+y+1=t^3$ then $(8x+r)+(8y+7-r)+1=(2t)^3$ for every residue $r$, and
similarly for the other offsets below. The induction carries four families of graphs, all with ``cube'' meaning a
positive cube.

\begin{center}
\begin{tabular}{llll}
\toprule
graph & vertices & edge $xy$ when & sought\\
\midrule
$F(n)$ & $[0,n)$ & $x+y+2$ is a cube & Hamiltonian cycle\\
$G(n)$ & $[L,n)$ & $x+y+2$ is a cube & Hamiltonian path from $240$ to $241$\\
$H(n)$ & $[L,n)$ & $x+y+1$ is a cube & Hamiltonian path from $240$ to $241$\\
$B(m,n)$ & $A_x$, $x\in[L,m)$ & $A_xD_y$ when $x+y+1$ & see below\\
 & $D_y$, $y\in[L,n)$ & \quad is a cube & \\
\bottomrule
\end{tabular}
\end{center}

$B(m,n)$ is bipartite and is used only with $|m-n|\le1$ and both bounds at least $T$; we name the sides so that
$m\ge n$. If $m=n$ we seek a Hamiltonian path from $A_{240}$ to
$D_{241}$; if one side is larger, a path from the vertex of index $240$ to the vertex of index $241$ on the larger
side (these are the only possible end patterns for a path in a bipartite graph with sides of these sizes).
$F(n)$ is the necklace problem, and cutting a necklace gives a chain.

\paragraph{Decomposition.} Let a parent graph have upper bound $u$ (for $B(m,n)$ with $m\ge n$, the rows use $m$ on the $A$ side and $n$ on the
$D$ side, and $u=m$). Its vertices with
index below $T$ form the \emph{core}. For a residue $r\in[0,8)$ put $c_r(u)=\lfloor(u+7-r)/8\rfloor$; the indices
$\ge T$ and $<u$ that are $\equiv r\pmod 8$ are exactly $8z+r$ with $L\le z<c_r(u)$. The rows below, taken together, split the non-core vertices into smaller graphs: five children for $F$ and $G$
(three bipartite ones, one $H$, one $G$), four for $H$ and eight for $B$; a row with a range of $r$ gives one graph
for each $r$.

\begin{center}
\begin{tabular}{llll}
\toprule
parent & residues & child & map into the parent\\
\midrule
$G(n)$, $F(n)$ & $r=0,1,2$, $s=6-r$ & $B(c_r(n),c_s(n))$ & $A_x\mapsto 8x+r$, $D_y\mapsto 8y+s$\\
$G(n)$, $F(n)$ & $3$ & $H(c_3(n))$ & $x\mapsto 8x+3$\\
$G(n)$, $F(n)$ & $7$ & $G(c_7(n))$ & $x\mapsto 8x+7$\\
$H(n)$ & $r=0,1,2,3$, $s=7-r$ & $B(c_r(n),c_s(n))$ & $A_x\mapsto 8x+r$, $D_y\mapsto 8y+s$\\
$B(m,n)$ & $r=0,\dots,7$, $s=7-r$ & $B(c_r(m),c_s(n))$ & $A_x\mapsto A_{8x+r}$, $D_y\mapsto D_{8y+s}$\\
\bottomrule
\end{tabular}
\end{center}

Every edge of a child maps to an edge of the parent: in the first row $(8x+r)+(8y+6-r)+2=8(x+y+1)$, in the second
$(8x+3)+(8y+3)+2=8(x+y+1)$, in the third $(8x+7)+(8y+7)+2=8(x+y+2)$, and in the last two
$(8x+r)+(8y+7-r)+1=8(x+y+1)$. Together the rows for each parent use every residue class once. Writing $u=8q+d$ with $0\le d\le7$,
every $c_r(u)$ is $q$ or $q+1$. So when every bound of the parent is at least $N$ (for $B(m,n)$: $n\ge N$), every
child bound is at least $\lfloor N/8\rfloor=T$ and smaller than the parent's largest bound, and the two sides of every
bipartite child differ by at most one (for $B(m,n)$ with $n\le m\le n+1$ the arguments $m+7-r$ and $n+r$ of the two
floors differ by at most $8$); after renaming its sides, each bipartite child is again of the admissible
form.

\paragraph{Skeletons.} Replace each child by two \emph{tokens}, standing for the two prescribed ends of its path, mapped
into the parent. A \emph{skeleton} is an ordering of the core and all tokens in which the two tokens of each child are
adjacent, every other pair of neighbours (and for $F$ the last and first) is an edge of the parent between the
vertices they represent, and the ends are the prescribed ends of the parent. Replacing each token pair by the child's
path (reversed if needed) gives a Hamiltonian path or cycle of the parent: the joins are edges by construction, the
child paths use child edges, which are parent edges, and the decomposition covers every vertex once.
Figure~\ref{fig:skel} shows the shape.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.95cm,y=0.9cm]
  \fill[softblue] (0,0) rectangle (3,0.6); \node at (1.5,0.3) {\small core};
  \foreach \i/\c in {0/rust,1/inkblue,2/rust,3/inkblue,4/rust} {
    \pgfmathsetmacro{\xa}{3.4+2.4*\i}
    \fill[softrust] (\xa,0) rectangle ({\xa+2},0.6);
    \node at ({\xa+1},0.3) {\small child};
  }
  \draw[thick,inkblue] (0.2,0.9) .. controls (1,1.6) and (3,1.6) .. (3.6,0.9);
  \draw[thick,inkblue] (5.2,0.9) .. controls (5.6,1.6) and (6.2,1.6) .. (6,0.9);
  \draw[thick,inkblue] (7.6,0.9) .. controls (8,1.5) and (2,2.2) .. (1.4,0.9);
  \draw[thick,inkblue] (2.6,0.9) .. controls (3,2.4) and (9.6,2.4) .. (10.4,0.9);
  \draw[thick,inkblue] (12.2,0.9) .. controls (12.6,1.6) and (13,1.6) .. (13.2,0.9);
  \draw[decorate,decoration={brace,mirror,amplitude=5pt}] (0,-0.1) -- (3,-0.1) node[midway,below=6pt] {\small $[0,T)$};
  \draw[decorate,decoration={brace,mirror,amplitude=5pt}] (3.4,-0.1) -- (15.0,-0.1)
     node[midway,below=6pt] {\small residue classes of $[T,n)$ modulo 8, singly or in pairs: smaller instances};
\end{tikzpicture}
\caption{Schematic of a skeleton: each child is a path through one residue class (or a pair of classes) of the
numbers at least $T$; the core numbers below $T$ and short joins (arcs) link the child paths into one path or
cycle. The joins depend only on the core and on the two fixed ends of each child.}
\label{fig:skel}
\end{figure}

The tokens represent the vertices $8\cdot240+r$ and $8\cdot241+r$ (or the $B$-side versions), which do not depend on
$u$; which ends a bipartite child has depends only on the comparison of $c_r$ and $c_s$, which depends only on
$u\bmod 8$ (and, for $B$, on whether $m=n$ or $m=n+1$, after naming the larger side $A$). The core does not depend on
$u$ either. So a skeleton found for one $u$ serves every $u'\equiv u\pmod 8$ with $u'\ge N$: eight skeletons for each
of $F,G,H$ and sixteen for $B$, forty in all.

\begin{proposition}[finite statements]\label{prop:finite}
\begin{enumerate}
\item All forty skeletons exist.
\item $G(n)$ and $H(n)$ have the required paths for $T\le n\le N$, and $B(m,n)$ for $T\le n\le m\le N$, $m-n\le1$.
\item $F(n)$ has a Hamiltonian cycle for $473\le n<N$, and there are cubic chains of every length $385\le n\le472$.
\end{enumerate}
\end{proposition}

These are verified from an explicit certificate (Section~\ref{sec:cert}).

\begin{proof}[Proof of Theorems~\ref{thm:chain} and~\ref{thm:neck}, existence]
Call $G(n)$, $H(n)$ with $n\ge T$, and $B(m,n)$ with $T\le n\le m\le n+1$, admissible. By strong induction on the
largest bound $u$, every admissible graph has the required path: for $u\le N$ by Proposition~\ref{prop:finite}(2);
for $u>N$ every bound is at least $u-1\ge N$, so by the decomposition paragraph the children are admissible with
largest bounds below $u$, have paths by induction, and are substituted into the skeleton for the residue of $u$ (and,
for $B$, for the case $m=n$ or $m=n+1$). The same substitution in the skeleton for
$F(n)$ gives a necklace for every $n\ge N$; Proposition~\ref{prop:finite}(3) gives necklaces for $473\le n<N$ and
chains for $385\le n\le472$, and a necklace cut anywhere is a chain. With Proposition~\ref{prop:small} for $305$ and
$333$, this proves the ``if'' parts. The ``only if'' parts are Lemma~\ref{lem:deg} and Proposition~\ref{prop:small}.
\end{proof}

\section{The certificate and how it is checked}\label{sec:cert}

The certificate (\texttt{proof.txt}, 5.6\,MB, 68{,}778 rows) lists the forty skeletons, then the paths of Proposition~\ref{prop:finite}(2) as three series ($G$, $H$, $B$) in
which the first row is a full listing and each later row turns the previous listing into the next one by appending
the new largest vertex and reversing suffixes (P\'osa rotations \cite{P76}), then the chains and necklaces of lengths $385$ to $949$ written out in full, and finally the cycles of $F$
for $950\le n<N$ as a fourth such series. Two programs check it. The first, written with the certificate, is a C++ program that rebuilds
each listing and tests every edge from scratch. The second, written independently from the format description only,
in Python with exact integer cube tests, re-derives the children, tokens and represented vertices of every skeleton
and checks each of the 68{,}778 listings in full (permutation, ends, every edge, and closure for cycles). Both accept
the certificate. The same Python program also checks the degree facts of Lemma~\ref{lem:deg}.

The arithmetic of the induction is checked in Lean~4 with Mathlib (module
\texttt{LeanProofs.\allowbreak CubicChains.\allowbreak Basic}): the edge lifts for all five rows of the
decomposition, the bounds $c_r(u)\in\{q,q+1\}$ and $T\le c_r(u)<u$, the balance of every bipartite child, the
exact covering of $[T,u)$ by the residue classes (each index has exactly one representation, and every representation
lies in $[T,u)$), and the degree-one facts of Lemma~\ref{lem:deg}: in every range $1..n$ with $n$ as stated there, $256$,
$343$ and $344$ are adjacent to $87$, $169$ and $168$ and to nothing else. The substitution argument, the
certificate itself and the full degree count are not formalised.

\begin{remark}
A program that expands the substitution builds actual chains and necklaces; it was run
at fourteen sizes from $385$ to $1{,}234{,}567$, and the necklaces for $n=122{,}881$ and $n=1{,}234{,}567$ were
checked again by a separate short script (permutation and every cyclic sum). The proof does not depend on it.
\end{remark}

\paragraph{Data and code.} The certificate \texttt{proof.txt}, both checking programs, the construction program, the
two small-case searches and the Lean files are in the folder \texttt{cubic-chains} of
\url{https://github.com/jvvk/mathematics} (tag \texttt{cubic-chains-v1}), archived on Zenodo at
\href{https://doi.org/10.5281/zenodo.25829185}{doi:10.5281/zenodo.25829185}.

\section*{Acknowledgement and use of AI}
The author used AI tools in this work. OpenAI's Codex (GPT-6.3-Astra) found the induction by dilation by~8, the
four graph families and the skeletons, and produced the certificate and its C++ checker. Anthropic's Claude (Opus~5.5)
wrote the independent checker, settled the lengths $295$ to $343$ by two searches, wrote the Lean proofs and drafted
the text. The author is responsible for the content.

\end{document}